\documentclass[11pt,a4paper]{article}
\usepackage{typearea}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\definecolor{GoetheBlue}{HTML}{004A6F}
\definecolor{GoetheRed}{HTML}{960324}
\definecolor{GoetheLightBlue}{HTML}{E3F1FB}
\definecolor{GoetheLightBlueTwo}{HTML}{C6E2F7}
\usepackage[font=small,labelfont=bf,hypcap=false,skip=4pt]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Calder\'on problem with local measurements for Lipschitz conductivities},
  pdfauthor={Bastian Harrach},
  pdfkeywords={Calderon problem, local boundary data, piecewise Lipschitz conductivities}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Ld}{L_\diamond}
\newcommand{\Hd}{H_\diamond}
\newcommand{\dx}[1][x]{\,{\rm d}#1}
\newcommand{\Sph}{\mathbb S^{d-1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diver}{div}
\allowdisplaybreaks[1]
\title{The Calder\'on problem with local measurements\\for Lipschitz conductivities}
\author{Bastian Harrach}
\newcommand{\affiliation}{Institute of Mathematics, Goethe University Frankfurt,
  Frankfurt am Main, Germany}
\newcommand{\authoremail}{harrach@math.uni-frankfurt.de}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
    \centering
    {\LARGE\@title\par}
    \vspace{1.1em}
    {\large\@author\par}
    \vspace{0.45em}
    {\small\affiliation\par}
    \vspace{0.15em}
    {\small\href{mailto:\authoremail}{\texttt{\authoremail}}\par}
    \vspace{0.3em}
  \endgroup}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We give a dimension-independent proof that
local Neumann-to-Dirichlet measurements determine a Lipschitz
conductivity on a bounded Lipschitz domain in $\R^d$, $d\ge2$.
Currents are applied and voltages measured on the same arbitrarily
small open part of the boundary. Lipschitz regularity up to the boundary
is required only near one measurement point. We determine the conductivity
throughout any connected subregion reached from there in which it is
locally Lipschitz. Elsewhere we only assume boundedness and uniform
positivity. Localized potentials and a range argument yield
uniqueness also for piecewise Lipschitz conductivities on unknown
finite partitions into Lipschitz domains.
\end{abstract}

\section{Introduction and main results}
Let $\Omega\subset\R^d$, $d\ge2$, be a bounded Lipschitz domain and let
$\Sigma\subseteq\partial\Omega$ be nonempty and relatively open.
We consider the Calder\'on problem of determining the conductivity
$\sigma$ in
\[
  \nabla\cdot(\sigma\nabla u)=0\qquad\text{in }\Omega
\]
from current and voltage measurements on $\Sigma$.

All functions are real-valued. We write $L^\infty_+(\Omega)$ for the
$L^\infty$-functions with positive essential infimum, and similarly
on other open sets. We identify functions with their restrictions to
smaller sets and use traces on the boundary.
For a set $Q$ of finite positive measure we write
\[
  \Ld^2(Q)=L^2(Q)/\1,\qquad
  \|u\|_{\Ld^2(Q)}=\min_{c\in\R}\|u-c\|_{L^2(Q)} .
\]
Here we take functions modulo constants and identify each class
with its representative of mean zero on $Q$.
In particular, currents in $\Ld^2(\Sigma)$ have integral zero.
We write $\Hd^1(\Omega)$ for the functions in $H^1(\Omega)$ whose
trace has mean zero on $\Sigma$.

For $\sigma\in L^\infty_+(\Omega)$ the \emph{local Neumann-to-Dirichlet map}
is given by
\[
  \Lambda_\Sigma(\sigma)\colon \Ld^2(\Sigma)\to\Ld^2(\Sigma),
  \qquad g\mapsto u_\sigma^g|_\Sigma ,
\]
where $u_\sigma^g\in\Hd^1(\Omega)$ is the unique solution of
\[
 \int_\Omega \sigma\nabla u_\sigma^g\cdot\nabla v\dx
    =\int_\Sigma gv\dx[s] \quad\text{for all }v\in H^1(\Omega).
\]
Here $\dx[s]$ denotes surface measure. Thus we apply a current $g$ on
$\Sigma$, insulate the remaining boundary and measure the voltage on
$\Sigma$.

\begin{theorem}\label{main}
Let $O\subseteq\R^d$ be open with $O\cap\Omega$ connected and
$\Sigma:=O\cap\partial\Omega$ nonempty.
For $\sigma_1,\sigma_2\in L^\infty_+(\Omega)\cap W^{1,\infty}(O\cap\Omega)$ we have
\[
  \Lambda_\Sigma(\sigma_1)=\Lambda_\Sigma(\sigma_2)
    \quad\Longrightarrow\quad \sigma_1=\sigma_2\quad\text{a.e.\ in }O\cap\Omega .
\]
\end{theorem}

In particular, taking $O=\R^d\setminus(\partial\Omega\setminus\Sigma)$
gives uniqueness throughout $\Omega$ from any open measurement patch.

In fact, $\sigma_j\in L^\infty_+(\Omega)\cap W^{1,\infty}_{\rm loc}(O\cap\Omega)$
suffices if both conductivities are Lipschitz up to the boundary near
one point of $\Sigma$. Indeed, equality of the maps passes to any
smaller open patch by extending currents by zero and subtracting the
mean voltage on that patch. Starting in a small boundary chart at
this point, we can reach any point of $O\cap\Omega$ by a finite chain
of balls compactly contained there. Apply Theorem~\ref{main} with the
union of the chart and the balls in place of $O$.

We call $\sigma$ \emph{piecewise Lipschitz} if there are finitely many
pairwise disjoint Lipschitz domains in $\Omega$ covering $\Omega$ up to
a null set such that $\sigma$ belongs to $W^{1,\infty}$ on each of them.

\begin{corollary}\label{piecewise}
For piecewise Lipschitz $\sigma_1,\sigma_2\in L^\infty_+(\Omega)$,
\[
 \Lambda_\Sigma(\sigma_1)=\Lambda_\Sigma(\sigma_2)
   \quad\Longleftrightarrow\quad \sigma_1=\sigma_2\quad\text{a.e.\ in }\Omega .
\]
The two partitions may be different and unknown.
\end{corollary}

The proof only uses that there are finitely many closed sets, one of them
$\partial\Omega$, that are Lipschitz graphs near each of their points, such
that both conductivities are in $W^{1,\infty}$ on each component of their
complement in $\Omega$. With hyperplanes
as surfaces it covers finite sums of Lipschitz functions times
characteristic functions of polytopes.

\paragraph{Related work.}
For Calder\'on's problem \cite{Cal} with full boundary measurements,
the classical results of Sylvester
and Uhlmann \cite{SU} and Astala and P\"aiv\"arinta \cite{AP} concern
smooth conductivities in $d\ge3$ and bounded measurable conductivities
in the plane, respectively.
Haberman and Tataru \cite{HT} treated $C^1$ conductivities and
Lipschitz conductivities with small logarithmic gradients.
Haberman \cite{Hab} proved uniqueness in $W^{1,d}$ for $d=3,4$,
and Caro and Rogers \cite{CR} for general Lipschitz conductivities
in $d\ge3$. For recent results on lower regularity for full
data see \cite{CJLT2,Liu}. In three dimensions boundedness and uniform
positivity alone do not suffice \cite{Ominus}.

For partial data in higher dimensions we refer to Kenig, Sj\"ostrand
and Uhlmann \cite{KSU}, Isakov \cite{I} and Krupchyk and Uhlmann
\cite{KU}. For local data with a known boundary layer see
Alessandrini and Kim \cite{AK}. On the three-dimensional ball Liu
\cite[Proposition~7.1]{LiuUCP} shows that local data determine the
full boundary map if the conductivities agree and are $C^{0,1/2}$
in a boundary layer.
For smooth conductivities on smooth domains, local Dirichlet-to-Neumann
data on an arbitrary open boundary patch suffice by
\cite[Corollary~1.3]{O}. See also \cite{CO,CFKU} and, for
Schr\"odinger potentials in $L^{d/2}$, \cite{CJLT}.
For Lipschitz conductivities the potential
$\Delta\sqrt{\sigma}/\sqrt{\sigma}$ need not even be a function.

On bounded planar domains, local Neumann-to-Dirichlet data determine
every $\sigma\in L^\infty_+(\Omega)$ if $\Sigma$ contains a compact
connected set with at least two points \cite[Theorem~3]{HP}.
On Lipschitz domains every nonempty relatively open boundary patch
satisfies this condition.

For piecewise analytic conductivities see \cite{KV}. For piecewise
polynomials on unknown polyhedral partitions even a single suitably
chosen current suffices \cite{HPo}.
Garde~\cite[Theorem~1.6]{garde2026uniqueness} determines piecewise
constant anisotropic conductivities from local Neumann-to-Dirichlet
data in $d\ge3$. He assumes a known Lipschitz partition and three
accessible tangent hyperplanes with pairwise nonparallel normals for
each cell.

While this work was in progress, Daniil Demin posted a preprint
\cite{D} on the three-dimensional Calder\'on problem. His
Theorem~1.1 gives uniqueness for $C^{0,1/2}(\overline\Omega)$
conductivities on smooth domains in $\R^3$ from local
Dirichlet-to-Neumann data on an arbitrary open boundary patch.
As we explain at the end of Section~\ref{sec:reduction}, a
straightforward adaptation of his argument also gives uniqueness
for piecewise $C^{0,1/2}$ conductivities in three dimensions from
the local Neumann-to-Dirichlet data of Corollary~\ref{piecewise}.

Our proof works in every dimension $d\ge2$ on Lipschitz domains.
Theorem~\ref{main} requires neither regularity nor unique continuation
outside $O\cap\Omega$. To our knowledge, Theorem~\ref{main} and
Corollary~\ref{piecewise} are new for $d\ge4$.

\paragraph{Idea of the proof.}
We extend both conductivities across $\Sigma$. By reciprocity, sources
in the added region give the same solutions there. The extension
lemma in Section~\ref{sec:interior} allows us to enlarge this region.
We keep the observation ball fixed and enlarge the region of sources.
By symmetry we may equally well fix the sources and compare the
solutions in a larger region.

For real analytic coefficients, Lassas, Liimatainen and Salo
\cite[Theorem~6.5]{LLS} studied the corresponding problem for
interior sources. Qiu, Xu, Zhao and Zhou \cite[Theorem~3.1]{Q}
adapted the local extension theorem of OpenAI \cite{O} to local
fundamental kernels.

We use logarithmic convexity and the interpolation argument of
\cite[Appendix~A]{CFKU} to continue the measurements in the source
and observation variables up to the diagonal. Thus a source in a
small ball for the second conductivity can be replaced by a source
of the same integral in a slightly larger ball for the first.
By duality this bounds the difference of the two solutions on the
smaller ball by the oscillation of the first solution on the larger one.
The bound may depend on the balls. An estimate on shrinking spheres,
adapted from \cite[Section~5]{O}, then gives equality of the solutions.

In Section~\ref{sec:reduction} we prove Theorem~\ref{main} and
Corollary~\ref{piecewise}. For the latter we use localized potentials to determine
the one-sided values at an interface. In the region already determined
we may replace both conductivities by a common Lipschitz extension of
these values. This removes the jump and allows us to apply
Theorem~\ref{main} again.

\section{An extension lemma}\label{sec:interior}
We show that sources and observations in an arbitrarily small ball
determine a locally Lipschitz conductivity throughout a bounded domain.
The two equations may have different boundary conditions.

On a bounded open set $B\subset\R^d$ we write
$D_\sigma=-\diver(\sigma\nabla)\colon H^1(B)\to H^{-1}(B)=H^1_0(B)^*$
for $\sigma\in L^\infty_+(B)$ and $D_j=D_{\sigma_j}$. We also use
$D_\sigma$ locally and call $u\in H^1_{\rm loc}(B)$ \emph{$\sigma$-harmonic}
if $D_\sigma u=0$.

For $\sigma_j\in L^\infty_+(B)$ we call a bounded linear operator
$S_j\colon L^2(B)\to H^1(B)$ a \emph{symmetric solution operator}
if
\[
 \int_B(S_jf)g\dx=\int_B f(S_jg)\dx\qquad (f,g\in L^2(B))
\]
and, for every $f\in L^2(B)$,
\[
 D_j S_jf=f\quad\text{in }B,\quad\text{i.e.,}\quad
 \int_B\sigma_j\nabla S_jf\cdot\nabla v\dx=\int_B fv\dx
 \qquad(v\in H^1_0(B)).
\]
One example is the solution operator with homogeneous Dirichlet data.
We extend sources by zero. Restricting both sources and solutions to
an open subset of $B$ again gives a symmetric solution operator.

For open $U\subseteq B$, the \emph{interior measurements} are given by
$L^2(U)\to L^2(U)$, $f\mapsto (S_jf)|_U$.

If the conductivities are locally Lipschitz in $B$, equality of these
measurements implies $\sigma_1=\sigma_2$ in $U$. Indeed, for compactly supported
$\varphi\in H^2(B)$ we have $D_j\varphi\in L^2(B)$ and
\[
 \int_B (S_jD_j\varphi)g\dx=\int_B(D_j\varphi)S_jg\dx
 =\int_B\varphi g\dx\qquad(g\in L^2(B)).
\]
Thus $S_jD_j\varphi=\varphi$. For $\varphi\in C_c^\infty(U)$ the source
$D_1\varphi$ is supported in $U$, so $S_2D_1\varphi=S_1D_1\varphi=\varphi$
there. Testing with $\varphi$ yields
$\int_U(\sigma_1-\sigma_2)|\nabla\varphi|^2\dx=0$, proving the claim by continuity.

We write $B_r=B_r(0)$. The following lemma is inspired by the local
metric extension theorem of OpenAI \cite[Theorem~3.1]{O}. We adapt
the idea of continuing equality across the boundary of a known region
from smooth metrics and Dirichlet Green functions to scalar Lipschitz
conductivities and symmetric solution operators.

\begin{lemma}[Concentric balls]\label{across}
Let $B_r\subset B_R$ be concentric balls, $0<r<R$, and let $S_j$ be
symmetric solution operators for
$\sigma_j\in L^\infty_+(B_R)\cap W^{1,\infty}(B_R)$. If
\[
 S_1 f=S_2 f\quad\text{in }B_r\quad\text{for all }f\in L^2(B_r),
\]
then $\sigma_1=\sigma_2$ in a neighborhood of $\overline{B_r}$.
\end{lemma}

\begin{corollary}[Open sets]\label{interior}
Let $U\subseteq V\subset\R^d$ be nonempty bounded open sets and
let $S_j$ be symmetric solution operators for
$\sigma_j\in L^\infty_+(V)\cap W^{1,\infty}_{\rm loc}(V)$. If
\[
 S_1 f=S_2 f\quad\text{in }U\quad\text{for all }f\in L^2(U),
\]
then $\sigma_1=\sigma_2$ in every connected component of $V$ meeting $U$.
\end{corollary}
\begin{proof}
We have seen that $\sigma_1=\sigma_2$ in $U$.
Let $A$ be a component of $\operatorname{int}_V\{\sigma_1=\sigma_2\}$
meeting $U$. For sources in $U\cap A$, unique continuation
(Lemma~\ref{radial} below) gives equality of the solutions in $A$.
By symmetry, sources in $A$ give equal solutions in $U\cap A$,
hence again in $A$.

If $\partial A$ meets $V$, choose $x\in A$ near such a point and $R$ with
$r:=\dist(x,\partial A)<R<\dist(x,\partial V)$.
Both conductivities lie in $W^{1,\infty}(B_R(x))$ and the measurements
agree on $B_r(x)$. By Lemma~\ref{across}, $\sigma_1=\sigma_2$ near
$\overline{B_r(x)}$, contradicting $\partial B_r(x)\cap\partial A\ne\emptyset$.
Thus $A$ is a component of $V$.
\end{proof}

The rest of this section proves Lemma~\ref{across}.

\subsection{Enlarging the source region}\label{sec:epsilon}
We first show that the sources giving zero measurements on a fixed
ball determine the conductivity in the source region up to a constant
factor.

\begin{lemma}[Sources with zero measurements]\label{zero-sources}
Let $0<r<R$ and let $S_j$ be symmetric solution operators for
$\sigma_j\in L^\infty_+(B_R)\cap W^{1,\infty}(B_R)$.
Let $Q\subseteq B_R\setminus\overline{B_r}$ be a domain. If
\[
 S_2f=0\ \text{in }B_r\quad\Longrightarrow\quad S_1f=0\ \text{in }B_r
 \qquad\text{for all }f\in L^2(Q),
\]
then $\sigma_2/\sigma_1$ is constant in $Q$.
\end{lemma}
\begin{proof}
Let $B\Subset Q$ be a ball and $\varphi\in C_c^\infty(B)$.
Since $S_2D_2\varphi=\varphi$ vanishes in $B_r$, so does
$w:=S_1D_2\varphi$. Now $w$ is $\sigma_1$-harmonic in
$B_R\setminus\overline B$, which is connected since $d\ge2$.
By unique continuation $w$ vanishes there, so $w|_B\in H^1_0(B)$.

Let $u\in H^1(B)$ be $\sigma_1$-harmonic. Testing $D_1w=D_2\varphi$
with an extension of $u$ to $H^1_0(B_R)$ gives
\[
 \int_B\sigma_2\nabla\varphi\cdot\nabla u\dx
 =\int_B\sigma_1\nabla w\cdot\nabla u\dx=0 .
\]
Thus $u$ is also $\sigma_2$-harmonic.

Set $c=\sigma_2/\sigma_1$ and choose the $\sigma_1$-harmonic
function $u$ with $u-c\in H^1_0(B)$. Since $u$ solves both equations,
$\sigma_1\nabla c\cdot\nabla u=cD_1u-D_2u=0$ a.e.
Testing the first equation with $u-c$ gives
\[
 \int_B\sigma_1|\nabla u|^2\dx
 =\int_B\sigma_1\nabla c\cdot\nabla u\dx=0 .
\]
Hence $u$ is constant in $B$ and $c$ is constant on $\partial B$.
For $x\in Q$ and $y$ sufficiently close to $x$, take the ball with
diameter $[x,y]$ to obtain $c(x)=c(y)$. Thus $c$ is locally constant
and hence constant in $Q$.
\end{proof}

For the rest of Section~\ref{sec:interior} let $G=B_{r/2}$.

\begin{lemma}[Enlarging the source region]\label{larger-sources}
Let the assumptions of Lemma~\ref{across} hold and let $Q\subseteq B_R$
be a domain with $\overline Q\cap\overline{B_r}\ne\emptyset$. If
\begin{equation}\label{enlarge}
 S_1 f=S_2 f\quad\text{in }G\qquad\text{for all }f\in L^2(Q),
\end{equation}
then $\sigma_1=\sigma_2$ in $Q$.
\end{lemma}
\begin{proof}
We have $\sigma_1=\sigma_2$ on $\overline{B_r}$. By
Lemma~\ref{zero-sources} with observation ball $G$, the ratio
$\sigma_2/\sigma_1$ is constant on each component of
$Q\setminus\overline{B_r}$. The closure of each component meets
$\overline{B_r}$, since otherwise the component would be both open
and closed in $Q$ and hence equal to $Q$. Thus the constant is one.
\end{proof}

Taking $Q=B_{r+\varepsilon}$, $0<\varepsilon<R-r$, gives
Lemma~\ref{across} under the additional assumption \eqref{enlarge}.
It suffices to prove \eqref{enlarge} on a small ball $Q$ about each
$p\in\partial B_r$. By symmetry this is equivalent to
\begin{equation}\label{observe}
 S_1 g=S_2 g\quad\text{in }Q\qquad\text{for all }g\in L^2(G).
\end{equation}

\subsection{Interpolation of interior measurements}\label{sec:cross}
We first interpolate the norm of a solution on three concentric
balls. We then apply interpolation in the source and observation
variables separately. We write $\|\cdot\|_U$ for the $L^2$-norm on
$U$. The constant $C>0$ may change from line to line.

\paragraph{Interior regularity.}
For positive locally Lipschitz $\sigma$ let
$P=-\sigma^{-1}D_\sigma=\Delta+\mathbf b\cdot\nabla$ with $\mathbf b=\nabla\log\sigma$.
Both $D_\sigma$ and $P$ map $H^2_{\rm loc}$ to $L^2_{\rm loc}$. Conversely,
$u\in H^1_{\rm loc}$ with $D_\sigma u\in L^2_{\rm loc}$ belongs to $H^2_{\rm loc}$.
By Caccioppoli's inequality,
$L^2_{\rm loc}$-limits of $\sigma$-harmonic functions are $\sigma$-harmonic. For these,
iteration of interior $W^{2,p}$ estimates for $\Delta$ and Sobolev
embedding bounds the $C^{1,\alpha}$ norm on smaller balls by the $L^2$
norm, for every $0<\alpha<1$.

\begin{lemma}[Three balls]\label{radial}
Let $0<a<b<c$ and let $\sigma\in L^\infty_+(B_c)\cap W^{1,\infty}(B_c)$.
For every $\sigma$-harmonic $u\in L^2(B_c)$ we have
\[
 \|u\|_{B_b}\le C\|u\|_{B_a}^\alpha\|u\|_{B_c}^{1-\alpha},
 \qquad 0<\alpha<\frac{\log(c/b)}{\log(c/a)} .
\]
\end{lemma}
\begin{proof}
We use the following logarithmic convexity argument, also needed
in the proof of Lemma~\ref{small}.
Let $\mathcal A\colon D(\mathcal A)\subset H\to H$ be symmetric in
a real Hilbert space $H$. On a compact interval take
$\mathbf u\in H^1$ with $\mathcal A\mathbf u\in L^2$ and
$\mathbf u'=\mathcal A\mathbf u+F$, $\|F\|\le C\|\mathbf u\|$.
Symmetry and difference quotients give
$(\mathcal A \mathbf u,\mathbf u)'=2(\mathcal A \mathbf u,\mathbf u')$ in distributions.
Adjoin the constant component $\sqrt\epsilon$
with operator zero to avoid division by zero. For
$N=(\mathcal A\mathbf u,\mathbf u)/\|\mathbf u\|^2$ we have
$|(\log\|\mathbf u\|)'-N|\le C$ and
\[
 N'=2\frac{\|(\mathcal A-N)\mathbf u\|^2+((\mathcal A-N)\mathbf u,F)}
               {\|\mathbf u\|^2}\ge-C^2/2 .
\]
Thus a primitive of $N+C^2t/2$ is convex and differs from
$\log\|\mathbf u\|$ by a function of bounded oscillation. Letting
$\epsilon\downarrow0$ gives, for $t_-<t<t_+$,
\begin{equation}\label{logconv}
 \|\mathbf u(t)\|\le C'\|\mathbf u(t_-)\|^{1-\theta}\|\mathbf u(t_+)\|^\theta,
 \qquad \theta=(t-t_-)/(t_+-t_-) .
\end{equation}
Here $C'$ depends only on $C$ and the interval length.
If $\|F\|\le C(\|\mathbf u\|+M)$ one simply adjoins the constant $M$ as well.

Use $t=\log|x|$ and $\omega=x/|x|\in\Sph$, the unit sphere.
Write $\nabla_{\Sph}$ and $\diver_{\Sph}$ for the tangential gradient
and divergence. For $Pu=0$ put
\[
 \mathbf u=(u_t,\nabla_{\Sph}u,u),\qquad
 \mathcal A(v,w,z)=(-\diver_{\Sph}w+z,\nabla_{\Sph}v,v).
\]
Here $\mathcal A$ maps $H^1$ triples on $\Sph$ with tangential middle
component to the corresponding $L^2$ triples and is symmetric in $L^2$.
The polar formula for $\Delta$ gives
\[
 \mathbf u_t-\mathcal A \mathbf u=
 \big(-u-(d-2)u_t-e^t \mathbf b\cdot(\omega u_t+\nabla_{\Sph}u),0,0\big).
\]
Hence \eqref{logconv} applies on any compact radial interval
away from zero, since $\mathbf u\in H^1_{\rm loc}$ in the cylinder.
The same calculation works in Cartesian coordinates $(t,z)$ for
functions compactly supported in $z$. Replace the spherical operators
by $\nabla_z,\diver_z$. The first component of the remainder is then
$Pu-u-\mathbf b\cdot\nabla u$, also for inhomogeneous equations.

Choose $a'<a<b<c'<c$ close to $a,c$ and use \eqref{logconv} between
$\log a'$ and $\log c'$. Interior estimates bound the endpoint norms
by $C\|u\|_{B_a}$ and $C\|u\|_{B_c}$. Integrate over $a<|x|<b$ and
add the inner ball. The resulting exponent $\log(c'/b)/\log(c'/a')$
tends to the stated upper bound.
\end{proof}
A chain of overlapping balls now gives unique continuation.

\paragraph{Source and observation sets.}
On an open product $X\times Y$ we consider bounded operators
\begin{equation}\label{both}
 T:L^2(X)\to L^2(Y),\qquad D_2Tf=0\text{ in }Y,\qquad
 D_1T^*g=0\text{ in }X .
\end{equation}
Here and below $T^*\colon L^2(Y)\to L^2(X)$ denotes the $L^2$ adjoint.
Restriction means extension of the input by zero and restriction of
the output. By local operators on an open subset of the product space we
mean such operators on small boxes covering this set that agree on
overlaps. They give a bounded operator
on every relatively compact open product by splitting both sets into
finitely many small measurable pieces and adding the pairings.
Agreement on smaller products makes the result independent of the
splitting. The equations follow locally by keeping the observation
set open and splitting only the inputs, and likewise for the adjoint.
Equality on a nonempty open product propagates throughout a connected
open set by unique continuation for $T$ and $T^*$ on overlapping boxes.

For locally Lipschitz conductivities, equal interior measurements on an
open set $W$ imply $\sigma_1=\sigma_2$ there as shown before Lemma~\ref{across}.
For disjoint $X,Y$ the restriction of $S_2$ satisfies
\eqref{both} if $X\subset W$, and that of $S_1$ if $Y\subset W$.
These operators agree when both sets lie in $W$.

\begin{lemma}[Transferring measurements]\label{prod}
For $i=1,2$ let $U_i\subseteq\R^d$ be open, $\sigma_i$ positive
and locally Lipschitz in $U_i$, and $V_i,O_i\subseteq U_i$ open.
Assume that every $\sigma_i$-harmonic $u\in L^2(U_i)$ satisfies
\[
 \|u\|_{O_i}\le C\|u\|_{V_i}^{\alpha_i}\|u\|_{U_i}^{1-\alpha_i},
 \qquad 0<\alpha_i<1,\quad \alpha_1+\alpha_2>1 .
\]
Let $A:L^2(V_1)\to L^2(U_2)$ and $B:L^2(V_2)\to L^2(U_1)$ be
bounded linear operators with $D_2Af=0$, $D_1Bg=0$ and
\[
 \int_{V_2}(Af)g\dx[y]=\int_{V_1} f(Bg)\dx
 \qquad(f\in L^2(V_1),\ g\in L^2(V_2)).
\]
There is an operator $T$ as in \eqref{both} on $O_1\times O_2$
agreeing with $A$ and $B^*$ on the respective overlaps.
\end{lemma}
\begin{proof}
We give a least-squares proof of the product interpolation in
\cite[Lemma~A.1]{CFKU}, cf.\ also \cite[Section~13.1]{D}.
Let $K:L^2(V_1)\to L^2(V_2)$ be given by $Kf=(Af)|_{V_2}$, so
$K^*g=(Bg)|_{V_1}$. For $h\in L^2(O_1)$ and $t>0$ minimize
\[
 \|B^*h-Kf\|^2+t^2\|f\|^2\quad\text{over }f\in L^2(V_1).
\]
The unique minimizer $f_t$ depends linearly and continuously on $B^*h$.
By the normal equation the residual $g_t=B^*h-Kf_t$ satisfies
$K^*g_t=t^2 f_t$. Interpolating $Bg_t$ gives
\begin{align*}
 \|g_t\|^2+t^2\|f_t\|^2
   &=(h,Bg_t)_{O_1}\\
   &\le C\|h\|\,(t^2\|f_t\|)^{\alpha_1}\|g_t\|^{1-\alpha_1}.
\end{align*}
Thus $\|g_t\|+t\|f_t\|\le Ct^{\alpha_1}\|h\|$. Since
$K(f_t-f_{t/2})=g_{t/2}-g_t$, interpolation of $A(f_t-f_{t/2})$
with exponent $\alpha_2$ yields
\[
 \|A(f_t-f_{t/2})\|_{O_2}\le Ct^{\alpha_1+\alpha_2-1}\|h\| .
\]
As $\alpha_1+\alpha_2>1$, the bound is summable for $t=2^{-n}$. Hence
\[
 Th=\lim_{n\to\infty}(Af_{2^{-n}})|_{O_2}
\]
defines a bounded operator with $\sigma_2$-harmonic values.
If $h$ is orthogonal to all $(Bg)|_{O_1}$, then $B^*h=0$ and $Th=0$.
Thus the values of $T^*$ lie in the closed span of these restrictions
and are $\sigma_1$-harmonic.

On $O_2\cap V_2$ we have $Th=B^*h$ since $g_t\to0$. For $h$ supported
in $O_1\cap V_1$, $B^*h=Kh$. Using $h$ as a competitor gives
$\|f_t\|\le\|h\|$ and $\|K(f_t-h)\|\le t\|h\|$.
Interpolation gives $Th=Ah$.
\end{proof}

\subsection{Fixed separation}\label{sec:comp}
We apply Lemma~\ref{prod} near $p\in\partial B_r$. Use coordinates
with origin $p$ and last axis in the direction of the outer normal.
The known ball then has center $-re_d$. We first keep the distance
between source and observation points bounded below relative to
the size of the neighborhood, cf.\ \cite[Proposition~3.5]{O}
and \cite[Lemma~3.1]{CFKU}.

\begin{lemma}[Fixed separation]\label{fixed}
Let the assumptions of Lemma~\ref{across} hold. For $M,\rho,\eta>0$
and all sufficiently small $t>0$ there are local operators $T$
as in \eqref{both} in a neighborhood of
\begin{equation}\label{separated}
       \{(x,y): |x|,|y|\le Mt,\ |x-y|\ge\rho t\}
\end{equation}
with $T=S_1$ where $y_d<-\eta t$ and $T=S_2$ where $x_d<-\eta t$.
\end{lemma}
\begin{proof}
Work in units of $t$. For any fixed $L>M$ and sufficiently small $t$,
the scaled domain contains $\overline{B_L}$ and the scaled known ball
contains $W=B_L\cap\{x_d<-\eta\}$, since $tL^2<2r\eta$.
The scaled solution operators are
$f\mapsto t^{-2}(S_j(f(\cdot/t)))(t\,\cdot)$.
We keep the same notation and choose $L$ below.

Let $e_i$ be the standard unit vectors and put $H=M+\eta+3$.
Consider the $d$ centers
\[
 -He_d,\qquad -He_d+e_i\quad (1\le i<d).
\]
The distances to these centers determine any point above the plane
$x_d=-H$. Indeed, differences of squared distances give the first
$d-1$ coordinates, and the distance to $-He_d$ then gives the last.
Thus for each pair in the given compact set we can choose a center $a$
and, interchanging variables if necessary, find
\[
 2<|x-a|<t_1<t_2<|y-a|<2H.
\]
Use finitely many such neighborhoods. For $s=|z-a|$ and $N>2H$ large
take in Lemma~\ref{prod}
\[
\begin{array}{lll}
 U_1=\{s<N\},& V_1=\{s<1\},& O_1=\{s<t_1\},\\
 U_2=\{1<s<N^2\},&
 V_2=B_{N/2}(a-2Ne_d),& O_2=\{t_2<s<2N\}.
\end{array}
\]
Take $L>H+1+N^2$. Use $S_2$ on $V_1\times U_2$ and $S_1$ on
$U_1\times V_2$. In both products the factors are disjoint.
Since $V_1,V_2\subset W$, the operators satisfy \eqref{both} and agree
on their overlap.

By Lemma~\ref{radial} we may take any $\alpha_1<1-\log t_1/\log N$
in $(0,1)$. We show that $\alpha_2>\log t_1/\log N$ is possible.
Let $u$ be $\sigma_2$-harmonic in $U_2$ with $\|u\|_{U_2}=1$.
Put $E=\|u\|_{\{N<s<3N\}}$.
A chain of balls gives
\[
 E\le C\|u\|_{V_2}^{\gamma}\|u\|_{\{N/2<s<4N\}}^{1-\gamma}
\]
with $\gamma>0$ independent of $N$. Indeed, cover $N\le s\le3N$
by a connected chain of balls of equal radius whose fourfold dilates
lie in the larger ring. Start with a ball in $V_2$ and apply
Lemma~\ref{radial} with radii in the ratio $1:3:4$ at each step.
Scaling fixes the number of balls. The constants $C$ may depend on $N$.

Fix $1<b<t_2/t_1$. Interior estimates bound the norms of $\mathbf u$
at radii $b,2N,N^2/2$ by $C,CE,C$, respectively. Apply \eqref{logconv}
on both sides of $2N$. For $N/2<s<4N$ we have
$|\log(s/(2N))|\le\log 4$, whereas $\log(2N/b)$ and $\log(N/4)$
tend to infinity. Thus the exponent of $E$ tends uniformly to one.
Integration and substitution give
\[
 E\le C\|u\|_{V_2}^{\gamma}E^{(1-\gamma)(1-\delta_N)}
 \qquad\text{with }\delta_N\to0 .
\]
Since $E>0$ by unique continuation, division gives
\[
 E\le C\|u\|_{V_2}^{\theta_N},\qquad
 \theta_N=\frac{\gamma}{\gamma+(1-\gamma)\delta_N}\to1 .
\]
Interpolating between $b$ and $2N$ now gives
\[
 \|u\|_{O_2}\le C\|u\|_{V_2}^{\alpha_2},\qquad
 \alpha_2=\theta_N\frac{\log(t_2/b)}{\log(2N/b)}.
\]
Since $\alpha_2\log N\to\log(t_2/b)>\log t_1$, we can achieve
$\alpha_1+\alpha_2>1$ on all the finitely many products with the same
$N$. Lemma~\ref{prod} gives $T$ on each product.
The sets $O_i\cap W$ are connected and meet $V_i$, so unique continuation
gives both stated identities. When the variables were interchanged,
interchange the indices as well and take the adjoint.

On an overlap consider the variable in the inner ball of the first
product. If it is in both inner balls, their intersection is convex
and contains the first center $a$, since the centers are less than
two units apart. Otherwise rotate the point about $a$ at fixed radius
away from the other center until it reaches height $-H$. The distance
to the other center does not decrease and stays below $t_1+2<2N$.
This also works for equal centers and in dimension two. Thus each
component of the overlap meets $W$ in this variable. Both operators
agree there with the same $S_j$, so unique continuation proves agreement
throughout the overlap.
\end{proof}

\subsection{Arbitrarily small separations}\label{sec:local}
We now fix a neighborhood of $p$ and remove the restriction on the
distance between the two points in \eqref{separated}.

\begin{lemma}[Arbitrarily small separations]\label{small}
Let the assumptions of Lemma~\ref{across} hold and let $p\in\partial B_r$.
There is a connected neighborhood $W\Subset B_R\setminus\overline G$
of $p$ with local operators $T$ as in \eqref{both} on
$\{(x,y)\in W\times W:x\ne y\}$. They agree with $S_1$ for $y$
in a nonempty open subset of $W\cap B_r$.
\end{lemma}
\begin{proof}
\emph{1. Continuation across a moving sphere.}
We use the following local observation, adapting
\cite[Proposition~2.2 and Appendix~A]{CFKU}.
Let $r(y)>0$ be smooth with $|\nabla r|<1$ and negative definite
Hessian of $\log r$. Let $|x_0-y_0|=r(y_0)$ and let $\sigma_1,\sigma_2$ be
positive and Lipschitz near $x_0$ and $y_0$, respectively. Then local
operators satisfying \eqref{both} where $|x-y|>r(y)$ near $(x_0,y_0)$
extend to a neighborhood of this point.

To prove this, for $w\in\R^d$ put
\[
 J(z)=s(z)\big(z-\tfrac12|z|^2 w\big),\qquad
 s(z)=\big(1-w\cdot z+\tfrac14|w|^2|z|^2\big)^{-1}.
\]
This is inversion in the unit sphere, translation by $-w/2$ and
inversion again, extended smoothly to zero. Thus
$|J(z)-J(z')|^2=s(z)s(z')|z-z'|^2$ wherever defined.
A conformal change of variables with length factor $s$ multiplies
the pulled back conductivity by $s^{d-2}$ and preserves local
Lipschitz regularity. At zero $\psi=p\cdot J$ satisfies
$\psi=0$, $\nabla\psi=p$ and
\begin{equation}\label{mob}
 \psi''[Z]:=Z^\top D^2\psi\,Z
   =2(p\cdot Z)(w\cdot Z)-(p\cdot w)|Z|^2 .
\end{equation}

\emph{Two scalar weights.}
By a dilation we may assume that $|x_0-y_0|=r(y_0)=1$.
Let $\omega=x_0-y_0$, $f=\log r$ and
\[
 \rho(x,y)=\log|x-y|-f(y),\qquad
 p_1=\omega,\qquad p_2=-\omega-\nabla r(y_0).
\]
Put $a=-p_2/|p_2|^2$ and $c=\omega\cdot a$. Then $c>1/2$
since $|\nabla r|<1$. Take
\[
 w=(I-2\omega\otimes\omega)(\omega-a)=(2c-1)\omega-a .
\]
Set $\psi_1(x)=p_1\cdot J(x-x_0)$ and $\psi_2(y)=p_2\cdot J(y-y_0)$.
Then $\rho-\psi_1-\psi_2$ vanishes to first order at $(x_0,y_0)$.

Let $\Pi$ project orthogonally onto $\omega^\perp$.
For tangent vectors $(t\omega+u,ta+v)$ with $u\perp\omega$ and $v\perp a$,
\eqref{mob} gives
\begin{align*}
 &(\rho-\psi_1-\psi_2)''[(t\omega+u,ta+v)]\\
 &\qquad=c|u-\Pi v/c|^2+(2-1/c)(|\Pi v|^2-c^2|v|^2/|a|^2)-f''[ta+v].
\end{align*}
Indeed the Hessian of $\log|x-y|$ acts by $I-2\omega\otimes\omega$
on the difference of the vectors. The choice of $w$ cancels both
terms involving $t$ from this part. Since $v\perp a$, projecting
$\omega$ onto $a^\perp$ gives $(\omega\cdot v)^2\le(1-c^2/|a|^2)|v|^2$.
Thus both terms preceding $-f''$ are nonnegative, and the Hessian
is positive definite on the tangent space. Adding a sufficiently large
multiple of $\rho^2$ gives positivity in all directions. Hence locally
\begin{equation}\label{support}
 \psi_1(x)+\psi_2(y)+\gamma(|x-x_0|^2+|y-y_0|^2)
  \le \rho+K\rho^2,\qquad 1+K\rho>0
\end{equation}
for some $\gamma,K>0$.

\emph{Interpolation.}
Rotate and dilate the two images under $J$ to obtain Cartesian
coordinates $(t_i,z_i)$ with $t_i=\psi_i$.
We use these coordinates only to prove the interpolation estimates
and apply Lemma~\ref{prod} to the preimages of the following sets.
Fix $R>0$ small. For small $h>0$ put $\delta=h^3$ and take
\begin{align*}
 U_i&=\{|t_i|<h,\ |z_i|<R\},\\
 V_i&=U_i\cap\{t_i>h-6\delta\ \text{or}\ |z_i|>R/2\},\\
 O_i&=\{-\delta<t_i<h-5\delta,\ |z_i|<R/2\}.
\end{align*}
Both $\overline V_1\times\overline U_2$ and
$\overline U_1\times\overline V_2$ lie in $\{\rho>0\}$.
Indeed, near the top the sum of the two weights is at least
$-6\delta$ and the quadratic gain in \eqref{support} is at least
a fixed multiple of $h^2$. At the sides the gain is at least a
fixed multiple of $R^2$.

Multiply a solution $u$ on $U_i$ by a smooth cutoff in $z_i$ equal to one
for $|z_i|\le5R/8$ and zero for $|z_i|\ge3R/4$, and extend by zero in $z_i$.
On $[-h+\delta,h-4\delta]$ the additional terms in the equation
for $\mathbf u$ are bounded in $L^2(\R^{d-1})$ by $C_\delta\|u\|_{V_i}$
by interior estimates on the support of the cutoff derivatives.
Adjoin $M=\|u\|_{V_i}$ in \eqref{logconv}. The endpoint norms
are bounded by $C_\delta\|u\|_{U_i}$ and $C_\delta\|u\|_{V_i}$.
The charts preserve $L^2$ norms up to fixed factors.
Integration gives the interpolation estimate of Lemma~\ref{prod}
with exponent $(h-2\delta)/(2h-5\delta)>1/2$.
Apply Lemma~\ref{prod} to the operator on $V_1\times U_2$
and the adjoint on $U_1\times V_2$. In $O_1\times O_2$ increasing $t_2$ at fixed
$z_2$ increases $\rho$, since $\partial_{t_2}\rho=1$ at the contact.
Thus any point on the positive side can be joined there to
$V_2\cap O_2$. Unique continuation identifies the extension.

\emph{2. Choice of the balls.}
Use the coordinates of Lemma~\ref{fixed} and put $e=e_d$, $Y=B_2$.
With $w=e/2$ in $J$ we have
\[
 s(z)=16/|z-4e|^2,\qquad J_d(z)=s(z)(z_d-|z|^2/4).
\]
Write the original point as $\lambda J(z)$ with $\lambda>0$ small.
This bends the known side so that the radii can shrink near zero
and stay bounded below on the unknown side near $\partial Y$.
The continuation argument in Step~1 applies in these coordinates.
Indeed, we again apply Lemma~\ref{prod} on the original sets,
using the new coordinates only for the interpolation inequalities.
On $B_3$ the transformed conductivities are
$s^{d-2}\sigma_j(\lambda J)$ up to a common constant factor.
Their ellipticity and logarithmic gradient bounds are uniform in $\lambda$.

Let $\eta=1/256$. For $y\in\overline Y$ and $0<\delta\le1$ we adapt
the radii in \cite[Section~4]{O} by setting
\begin{equation}\label{radii}
 \psi=y_d-|y|^2/8-1/32,\qquad
 w_\delta=\delta\log(1+e^{\psi/\delta}),\qquad
 r_\delta=\gamma w_\delta^\kappa
\end{equation}
with $\kappa\ge2$ and $\gamma>0$. The radii increase strictly with $\delta$.
For $r=r_\delta$, $f=\log r$ and $q=w_\delta/(\partial_\psi w_\delta)$,
we have $w_\delta\le q\le C$, $0\le\partial_\psi q\le1$ and
\[
 \nabla f=\kappa\nabla\psi/q,\qquad
 -f''=\frac{\kappa}{4q}I+\frac{\kappa\partial_\psi q}{q^2}\nabla\psi\otimes\nabla\psi .
\]
Since $1/2\le|\nabla\psi|\le3/2$, for any $0<\varepsilon<1$ we can
choose $\kappa$ large and then $\gamma$ small so that $\beta=|\nabla f|$
satisfies
\begin{equation}\label{profile}
 \beta\ge\varepsilon^{-2},\qquad -f''\ge\beta I/6,\qquad
 |f''|\le C\beta^2,\qquad r\beta^2\le\varepsilon
\end{equation}
uniformly in $\delta$, with an absolute $C$. Indeed
$r\beta^2=\gamma \kappa^2 w_\delta^{\kappa-2}|\nabla w_\delta|^2$.
In particular $|\nabla r|<1$ and, for small $\varepsilon$, $r<1/4$.
We will use the quantitative bounds in Lemma~\ref{est}.

On $\overline V$ with $V=B_{1/32}$ we have $\psi<0$, so the radii tend uniformly to zero.
On the other hand, $J_d(y)\ge-\eta$ implies
$y_d\ge|y|^2/4-9\eta/4$. Thus $\psi\ge1/32$ if also $|y|\ge1$.
Choose $\rho>0$ so small that
\begin{equation}\label{margin}
 r_1>4\rho\text{ on }\overline Y,\qquad
 r_\delta>4\rho\text{ if } |y|\ge1,\ J_d(y)\ge-\eta .
\end{equation}
The set $\{J_d<-\eta\}$ meets $V$, for instance at $-e/64$.

\emph{3. Removing the lower bound on the radii.}
Apply Lemma~\ref{fixed} with $M=13$, separation $\rho/4$,
$\eta=1/256$ and $t=\lambda$ so small that $\lambda J(\overline{B_3})$
lies in the original domain outside $\overline G$.
On $B_3$ we have $|J(z)|\le12$ and
$|J(z)-J(z')|\ge |z-z'|/4$. Thus in the new coordinates $T$ is
defined for $x,y\in B_3$ with $|x-y|>\rho$. Where $J_d(y)<-\eta$,
the observation point lies in the known ball and $T=S_1$.
Extend $T$ there by $S_1$ for all $x\ne y$.

We claim that $T$ extends to
\begin{equation}\label{tube}
 y\in Y,\qquad r_\delta(y)<|x-y|<1/2
\end{equation}
for every $0<\delta\le1$. By \eqref{margin} this holds for $\delta=1$,
and for all $\delta$ if $|y|\ge1$. Write $x=y+s\omega$,
$\omega\in\Sph$. All extensions agree on their overlaps by unique
continuation, since increasing $s$ leads to the original region.

Let $\delta_*$ be the infimum of the $\delta$ for which $T$ extends
to \eqref{tube}. If $\delta_*>0$, the union gives the extension for
$\delta_*$ by continuity of the radii. The continuation argument above extends $T$
across $s=r_{\delta_*}(y)$. Take boxes in
$(y,\omega,s-r_{\delta_*}(y))$ centered on this surface.
On each overlap, increasing $s$ again reaches the known side within
the overlap. Hence the extensions agree. Compactness of
$\overline{B_1}\times\Sph$ now gives \eqref{tube} for some
$\delta<\delta_*$, a contradiction.

As $r_\delta\to0$ on $V=B_{1/32}$, this gives the assertion on
$W=\lambda J(V)$ in the original coordinates. Indeed, $V$ meets
$\{J_d<-\eta\}$ and all distances in $V$ are less than $1/2$.
\end{proof}

\paragraph{Local comparison.}
Let $U\Subset Q\Subset W$ be open. For $g\in L^2(G)$ write
$u_j=S_jg$. We claim that
\begin{equation}\label{compare}
             \|u_2-u_1\|_U\le C_{U,Q}\|u_1\|_{\Ld^2(Q)} .
\end{equation}
Only the right hand side is taken modulo constants.
For $\xi\in C_c^\infty(Q)$ equal to one near $\overline U$ we have
\begin{equation}\label{transfer}
       TD_1(\xi u_1)=u_2,\qquad TD_1\xi=1\quad\text{in }U .
\end{equation}
Indeed, the first source is supported on $\supp\nabla\xi$.
The resulting $\sigma_2$-harmonic function is independent of $\xi$,
since the difference of two cutoffs times $u_1$ is in $H^2$ with
compact support away from $\overline U$ and $D_1T^*=0$ there.
Allowing $U,Q$ to vary gives a single solution on $W$.
Where $T=S_1$ in Lemma~\ref{small} it equals
$S_1D_1(\xi u_1)=u_1=u_2$. Unique continuation proves the first identity.
The same argument for the pair $1,1$ gives the second.

Subtract the mean $c$ of $u_1$ on $Q$. By \eqref{transfer}, the
product rule and Caccioppoli's inequality,
\[
 \|u_2-c\|_U=\|TD_1(\xi(u_1-c))\|_U\le C_{U,Q}\|u_1-c\|_Q .
\]
The triangle inequality gives \eqref{compare}. Equivalently, for
each $f\in L^2(U)$ there exists $F\in\Ld^2(Q)$ such that
\begin{equation}\label{correction}
 S_2f=S_1(f+F)\quad\text{in }G,\qquad \|F\|_Q\le C_{U,Q}\|f\|_U .
\end{equation}
Indeed, by \eqref{compare} the map
$[u_1|_Q]\mapsto\int_U f(u_2-u_1)\dx$ is bounded.
Riesz representation on the closure of its domain and symmetry give
\eqref{correction}. Conversely, testing \eqref{correction} with $g$
gives \eqref{compare} by duality, since $\int_Q F\dx=0$.

\subsection{Proof of the extension lemma}\label{sec:conclude}
The constant in \eqref{compare} may depend on the sets. We represent
the difference of the two solutions by sources on shrinking balls.
To bound their action on local solutions we will use a single estimate
on the unit sphere, proved in Subsection~\ref{sec:estimate}.

\begin{proof}[Proof of Lemma~\ref{across}]
Fix $p\in\partial B_r$. Use the coordinates $\lambda J$ of
Lemma~\ref{small}, decreasing $\lambda$ so that
$\lambda J(\overline{B_3})\subset W$ and $J_d<-\eta$ in $B_3$
implies that the original point lies in the known ball.
Write $u_j=(S_jg)(\lambda J(\cdot))$ for $g\in L^2(G)$.
Denote the transformed conductivities again by $\sigma_j$. Then
\[
 P_ju_j=0\quad\text{in }B_3,\qquad
 P_j=\Delta+b_j\cdot\nabla,\qquad b_j=\nabla\log\sigma_j .
\]
Use $Y=B_2$, $V=B_{1/32}$ and $r=r_\delta(y)$ from \eqref{radii}
with $\varepsilon$ in \eqref{profile} sufficiently small for
Lemma~\ref{est}. Fix $\rho$ as in \eqref{margin}.
Constants denoted by $C$ are independent of $\delta$. The local
constants $C_{U,Q}$ may depend on the balls.

\emph{Sources on small balls.}
For balls $U\Subset Q\Subset B_3$ let $c$ be the mean of $u_1$ on $Q$.
By \eqref{compare} on the images of $Q$ and an intermediate ball,
change of variables and the interior estimates, for $0<\alpha<1$,
\begin{equation}\label{localdiff}
 \|u_j-c\|_{C^{1,\alpha}(\overline U)}
       \le C_{U,Q}\|u_1\|_{\Ld^2(Q)},\qquad j=1,2 .
\end{equation}
Here we may subtract $c$ in the quotient norm before changing variables.

For fixed $\delta$ cover $Y$ by such $U\Subset Y$ with
$\overline Q\subset B_{r(y)}(y)$ for all $y\in\overline U$.
On the closure of the restrictions $[u_1|_Q]$ in $\Ld^2(Q)$ let
$a_j(\cdot,y)$ represent the functional $[u_1|_Q]\mapsto u_j(y)-c$.
Thus, taking mean-zero representatives,
\[
 u_j(y)-c=\int_Q a_j(x,y)u_1(x)\dx,\qquad y\in U .
\]
By \eqref{localdiff} the difference quotients in $y$ converge in
operator norm and the derivatives are H\"older continuous. Hence
$a_j\in C^{1,\alpha}(\overline U;L^2(Q))$ by the Riesz isometry.
Pairing with the dense set of restrictions gives
$\Delta_y a_j=-b_j\cdot\nabla_y a_j$ as a distribution with values
in this closed subspace. Thus $a_U=a_2-a_1$ satisfies
\[
             P_{2,y}a_U=(b_1-b_2)\cdot\nabla_y a_1 .
\]

Take $\chi\in C_c^\infty(Y)$ equal to one near $\overline{B_1}$.
Write $\chi=\sum_U\chi_U$ using finitely many $\chi_U\in C_c^\infty(U)$
and put $a=\sum_U\chi_U a_U$, extending by zero. Then $a$ is compactly
supported in $|x-y|<r(y)$ and
\begin{equation}\label{reproduce}
  \int_{B_3} a(x,\cdot)\dx=0,\qquad
  \int_{B_3} a(x,\cdot)u_1(x)\dx=\chi(u_2-u_1) .
\end{equation}
Applying $P_2$ in $y$ with $x$ fixed gives
\begin{align}
 \int_{B_3}(P_{2,y}a)u_1\dx
  &= (P_2\chi)(u_2-u_1)+2\nabla\chi\cdot\nabla(u_2-u_1)
       \notag\\
  &\quad+\chi(b_1-b_2)\cdot\nabla u_1 .                       \label{rhs}
\end{align}
Using these representatives for $\Delta_y a_j$ gives the identities
for all $g$ outside a single null set.

\emph{Testing with local solutions.}
Fix such a $y$ and suppose $\|u_1\|_{\Ld^2(B_r(y))}\le |B_r(y)|^{1/2}$.
The last term in \eqref{rhs} is bounded by $C/r$ by the interior
gradient estimate. On $\{J_d<-\eta\}$ the first two terms vanish.
On the rest of $\supp\nabla\chi$ we have $r>4\rho$ by \eqref{margin}.
A finite cover by fixed balls $U\Subset Q$ with $Q\subset B_r(y)$
for $y\in U$ gives a uniform bound for these terms by \eqref{localdiff}.

The resulting bound
\[
 \left|\int_{B_r(y)}(P_{2,y}a)u\dx\right|
       \le \frac C{r|B_r(y)|^{1/2}}\|u\|_{\Ld^2(B_r(y))}
\]
extends from $u_1$ to every $\sigma_1$-harmonic $u\in H^1(B_r(y))$
by Runge approximation. Indeed, in the original coordinates
$Q=\lambda J(B_r(y))$ is a ball. If $F\in L^2(Q)$ is orthogonal
to all $(S_1g)|_Q$, symmetry gives $S_1F=0$ in $G$, hence outside
$\overline Q$ by unique continuation. Thus $S_1F|_Q\in H^1_0(Q)$.
Testing with an extension as in Lemma~\ref{zero-sources} gives
orthogonality to every first solution in $H^1(Q)$. This proves
the required $L^2$ approximation after changing variables.

Here $H^s$ without a specified domain means $H^s(\Sph)$, with duality
relative to $L^2(\Sph)$. For $h\in H^{1/2}$ let $u_h\in H^1(B_r(y))$
solve
\[
 D_1u_h=0\quad\text{in } B_r(y),\qquad u_h(y+r\omega)=h(\omega).
\]
Write $(\cdot,\cdot)$ and $|\cdot|$ for the inner product and norm
in $L^2(\Sph)$, and $\|\cdot\|$ for the norm in $L^2(Y\times\Sph)$.
We also use $(\cdot,\cdot)$ for the duality of $H^{-1/2}$ and $H^{1/2}$.
Let $\Lambda:=\Lambda_{\Sph}^{\mathrm{DtN}}(1)\colon H^s\to H^{s-1}$
be the Dirichlet-to-Neumann map for the Laplacian on the unit ball.
For spherical harmonics $h$ of degree $k$ the harmonic extension
$|z|^k h(z/|z|)$ gives $\Lambda h=kh$. Since $-\Delta_{\Sph}$ has
eigenvalues $k(k+d-2)$, we have $\|h\|_{H^s}\simeq|\Lambda^s h|$
on the mean-zero subspace, where $\Lambda^t$ acts by $k^t$ for $k\ge1$.
We take its inverse powers to be zero on constants.
For a.e.\ $y$ define mean-zero $v(y),w(y)\in H^{1/2}$ by
\begin{equation}\label{tests}
 \begin{aligned}
  (\Lambda v,h)&=\int_{B_r(y)} a(x,y)u_h(x)\dx,\\
  (\Lambda w,h)&=\int_{B_r(y)} (P_{2,y}a)(x,y)u_h(x)\dx .
 \end{aligned}
\end{equation}
Both right hand sides vanish on constants and are continuous by
the scaled energy estimate
$\|u_h\|_{B_r(y)}\le C|B_r(y)|^{1/2}\|h\|_{H^{1/2}}$.
Measurability follows by using a countable dense set of traces,
since the rescaled Dirichlet solutions depend continuously on the
coefficient in $L^\infty$. The bound just proved gives
\[
 |(\Lambda w,h)|\le (C/r)\|h\|_{H^{1/2}},\qquad |w|\le C/r .
\]

\emph{Conclusion.}
Lemma~\ref{est} below gives $\|\Lambda^{1/2}v\|\le C\|rw\|\le C$.
For a.e.\ $y\in V$ take $h(\omega)=u_1(y+r\omega)-u_1(y)$. By
\eqref{reproduce} and \eqref{tests}, since $\chi=1$ on $V$,
\[
 |u_2(y)-u_1(y)|=|(\Lambda v(y),h)|
 \le Cr(y)|\Lambda^{1/2}v(y)|\,\|\nabla u_1\|_{L^\infty(B_{5/2})} .
\]
Here even the $H^1$ norm of $h$ is bounded by
$Cr(y)\|\nabla u_1\|_{L^\infty(B_{5/2})}$. Hence
\[
 \|u_2-u_1\|_V\le C\sup_V r_\delta\,\|\nabla u_1\|_{L^\infty(B_{5/2})}
       \longrightarrow0\qquad(\delta\downarrow0).
\]
Thus \eqref{observe} holds in the original coordinates on a ball
about $p$ in $\lambda J(V)$. Lemma~\ref{larger-sources} gives equality
of the conductivities there. Since $p$ was arbitrary, this proves the claim.
\end{proof}

\subsection{An estimate on shrinking balls}\label{sec:estimate}
We prove the estimate used above by adapting the spherical harmonic
argument of \cite[Section~5]{O} to bounded drifts. Only the bounds
\eqref{profile} on the radii enter the estimate.

\begin{lemma}[Shrinking balls]\label{est}
Let $\sigma_j\in L^\infty_+(B_3)\cap W^{1,\infty}(B_3)$, $Y=B_2$
and $r=r_\delta$ as in \eqref{radii}. Use $P_j$ and $\Lambda$ as above.
Let $a,\nabla_y a,\Delta_y a\in L^2(B_3\times Y)$ with $a$ compactly
supported in $\{(x,y):y\in Y,\ |x-y|<r(y)\}$ and
$\int_{B_3}a(x,\cdot)\dx=0$. For $v,w$ defined by \eqref{tests} we have
\begin{equation}\label{traceestimate}
                \|\Lambda^{1/2}v\|\le C\|rw\|
\end{equation}
if $\varepsilon$ in \eqref{profile} is sufficiently small.
Here $C$ and the smallness condition depend only on the dimension,
the ellipticity bounds and the bounds on $b_j$.
\end{lemma}
\begin{proof}
For fixed $r$ it suffices to consider smooth $\sigma_1$ and $a$.
Indeed, mollify $\log\sigma_1$ on $B_{5/2}$ and exponentiate.
This preserves the ellipticity and drift bounds. On the unit ball
the Dirichlet solutions converge in operator norm from $H^{1/2}$ to
$H^1(B_1)$ uniformly in $y$, by testing the difference equation with
the difference of the solutions. Mollifying the zero extension of $a$
preserves the zero integral in $x$ and, for small mollifier radii,
the support condition. We have convergence of $a,\nabla_y a,\Delta_y a$
in $L^2$, hence also of $P_{2,y}a$ since $b_2$ is bounded.
Thus \eqref{tests} gives convergence of $v,w$ in $L^2(Y;H^{1/2})$.

By Green's formula $\Lambda v$ is the conormal derivative of the solution of
$\diver_z(\sigma_1(y+rz)\nabla_z\varphi)=r^d a(y+rz,y)$ on the unit ball
with zero boundary values. Differentiating this fixed-domain problem
shows that $v$ is smooth. It has compact support in $y$.

\emph{1. The Laplacian.}
Put $f=\log r$ and $\beta=|\nabla f|$.
We work on finite sums of spherical harmonics with $C_c^\infty(Y)$
coefficients and their tuples, using formal $L^2$ adjoints, and pass
to the limit by truncation. Let $A_i$ differentiate the harmonic extension
in $z_i$ and restrict to the sphere. It lowers the degree by one and
$A_i^*$ raises it by one. Put
\[
 R_i=\Lambda^{-1} A_i^*\Lambda,\qquad
 X_i=\partial_i+f_i\Lambda,\quad Y_i=X_i^*=-\partial_i+f_i\Lambda,
\]
where $\partial_i=\partial_{y_i}$ and $f_i=\partial_i f$.
Since $R_i$ raises the degree, $[\Lambda,R_i]=R_i$, where $[A,B]=AB-BA$. Put
\[
 T_+=\sum_i R_i X_i,\qquad T_-=\sum_i R_i^*Y_i .
\]
Define $w^0$ by
\begin{equation}\label{flatop}
 r w^0=2T_+v+r\sum_i X_i^2 v .
\end{equation}
For a harmonic polynomial $u^0$ put $U^0(y,z)=u^0(y+r(y)z)$. Then
\begin{equation}\label{flattest}
             (\Lambda w^0,U^0)=\Delta_y(\Lambda v,U^0).
\end{equation}
Indeed, on the sphere $U^0=r^\Lambda u^0(y+\cdot)$, where $r^\Lambda$
multiplies degree $k$ by $r^k$. Apply $\Delta_y$ to
$(\Lambda r^\Lambda v,u^0(y+\cdot))$ and use
$\partial_i u^0(y+\cdot)=A_i u^0(y+\cdot)$. This gives
\[
 \Delta_y(\Lambda v,U^0)
 =\Big(\Lambda\Big(\Delta_y+2\sum_i R_i\partial_i\Big)r^\Lambda v,
                   u^0(y+\cdot)\Big).
\]
Since $\partial_i\circ r^\Lambda=r^\Lambda X_i$ and
$R_i r^\Lambda=r^{-1}r^\Lambda R_i$, this is \eqref{flattest}.

We first prove
\begin{equation}\label{flat}
 \|Nv\|\le C\|rw^0\|,\qquad
 Nv:=\big(\sqrt\beta\,\Lambda^{3/2} v,
          \beta^{-1/2}\Lambda^{1/2}\nabla_y v\big).
\end{equation}
We will then show that $\|r(w-w^0)\|\le C\varepsilon\|Nv\|$.

\emph{2. The first-order terms.}
For some $c_0>0$ we have
\begin{equation}\label{first}
  \|T_+v\|^2-\|T_-v\|^2\ge c_0\|Nv\|^2 .
\end{equation}
Both terms split orthogonally by degree, so take $v$ of degree
$k\ge1$. On this degree $R_i=\tau_k A_i^*$ and $R_i^*=\tau_{k-1}A_i$,
where $\tau_k=k/(k+1)$ for $k\ge0$. In particular $R_i^*$ annihilates
degree one. Put $m=2k+d-2$. Identifying spherical harmonics with
their homogeneous harmonic extensions, we have
\[
 A_i h=\partial_{z_i} h,\qquad
 A_i^*h=(m+2)\left(z_i h-\frac{|z|^2}{m}A_i h\right).
\]
Indeed, the polynomial on the right is harmonic. For $g$ of degree
$k+1$, integrating $\partial_{z_i}(hg)$ over the unit ball gives
$(h,A_i g)=(m+2)(z_i h,g)$ by orthogonality.
Green's formula and the orthogonal splitting of $z_i h$ give
\[
 \sum_i|A_i h|^2=km|h|^2,\qquad
 \sum_i|A_i^*h|^2=(m+2)^2(1-k/m)|h|^2 .
\]
Differentiate the formula for $A_i^*h$ in $z_j$ and pair with a
spherical harmonic of degree $k$. The term with $A_j A_i h$ drops out
by orthogonality. By the same integration formula, multiplication by
$z_i$ on degree $k-1$ followed by projection onto degree $k$ equals
$A_i^*/m$, also for $k=1$. Thus for a tuple $W=(W_i)_i$ of degree $k$,
\begin{align*}
 q(W)&:=\sum_{i,j}([A_j,A_i^*]W_j,W_i)\\
 &=(m+2)|W|^2+\frac2m\Big|\sum_i A_i W_i\Big|^2
 -\frac{2(m+2)}{m^2}\sum_{i,j}(A_i W_j,A_j W_i).
\end{align*}
By Cauchy--Schwarz the last sum is at most $km|W|^2$ in modulus. As $2k\le m$, this gives
$0\le q(W)\le Ck|W|^2$. For $W=\nabla_y h$ with $h$ compactly supported
in $y$, integration by parts interchanges the derivatives in the last
sum, giving
\[
 \int_Y q(\nabla_y h)\dx[y]=(m+2)\|\nabla_y h\|^2
 -\frac4{m^2}\Big\|\sum_i A_i\partial_i h\Big\|^2
 \ge m\|\nabla_y h\|^2 .
\]

On degree $k$, $[Y_j,X_i]=-2kf_{ij}$ with $f_{ij}=\partial_i\partial_j f$.
Integrating by parts in $y$ and using $\tau_{k-1}\le\tau_k$ gives,
with $\mathbf Yv=(Y_i v)_i$,
\begin{align*}
 \frac{\|T_+v\|^2-\|T_-v\|^2}{\tau_k^2}
 &\ge\int_Y q(\mathbf Yv)\dx[y]
     -2k\int_Y\sum_{i,j}f_{ij}(A_i^*v,A_j^*v)\dx[y]\\
 &\ge\int_Y q(\mathbf Yv)\dx[y]+c_1k^3\|\sqrt\beta\,v\|^2
\end{align*}
by $-f''\ge\beta I/6$. Apply the bounds for $q$ to
\[
 \nabla(v/\sqrt\beta)=-\beta^{-1/2}\mathbf Yv+
       (k\beta^{-1/2}\nabla f+\nabla(\beta^{-1/2}))v .
\]
Since $\beta\ge1$ and $|\nabla(\beta^{-1/2})|\le C\sqrt\beta$, we get
$k\|\beta^{-1/2}\nabla v\|^2\le
C(\int_Y q(\mathbf Yv)\dx[y]+k^3\|\sqrt\beta\,v\|^2)$, proving \eqref{first}.

\emph{3. The second-order terms.}
To retain the difference in \eqref{first}, subtract from
$\tfrac14\|rw^0\|^2$ the square
\[
 \Big\|T_-v+\tfrac r2\Big(\sum_jY_j^2+2\Delta f\,\Lambda\Big)v\Big\|^2 .
\]
The corrected sum differs from $\sum_j X_j^2$ only in the sign
of $2\nabla f\cdot\nabla_y\Lambda$. By \eqref{flatop} the difference of the squares equals
$\|T_+v\|^2-\|T_-v\|^2$ plus two errors.
With the inner product on $Y\times\Sph$ the mixed terms are
\[
 \sum_j\big(\langle rT_+v,X_j^2v\rangle-
            \langle rT_-v,Y_j^2v\rangle\big)
       -2\langle rT_-v,\Delta f\,\Lambda v\rangle .
\]
For each $i,j$, move one derivative in each product using
$[Y_j,rR_i]=[X_j,rR_i^*]=0$. This gives
\begin{align*}
 &\langle rR_i X_i v,X_j^2v\rangle-\langle rR_i^*Y_i v,Y_j^2v\rangle\\
 &\quad=\langle rR_iY_j X_i v,X_jv\rangle-
                \langle rR_iY_jv,X_jY_i v\rangle\\
 &\quad=-2\langle rf_{ij}R_i\Lambda v,X_jv\rangle
        -2\langle rf_{ij}R_iY_jv,\Lambda v\rangle
        -2\langle rf_iR_iY_jv,X_jv\rangle .
\end{align*}
Indeed, commute $Y_j$ past $X_i$ and $X_j$ past $Y_i$, then use
$Y_i rR_i^*=rR_i^*(Y_i-2f_i)$ to move $X_i$.
By the formulas for $A_i,A_i^*$, both $R_i,R_i^*:H^{1/2}\to H^{-1/2}$
are bounded. Since
\[
 \|\Lambda v\|_{H^{1/2}}\le C\beta^{-1/2}|Nv|,\qquad
 \|X_jv\|_{H^{1/2}}+\|Y_jv\|_{H^{1/2}}\le C\sqrt\beta|Nv|,
\]
the mixed terms are bounded by $C\int_Y r\beta^2|Nv|^2\dx[y]$.

The remaining error is
\[
 2\big\langle r^2\nabla f\cdot\nabla_y\Lambda v,\,
      (\Delta_y+\beta^2\Lambda^2+\Delta f\,\Lambda)v\big\rangle .
\]
On each degree integrate the first two terms by parts. For the
Laplacian use, with $F=r^2\nabla f$,
\[
 2\langle F\cdot\nabla_y v,\Delta_y v\rangle
 =\int_Y\Big((\diver F)|\nabla_y v|^2
   -2\sum_{i,j}\partial_j F_i(\partial_i v,\partial_j v)\Big)\dx[y].
\]
Use Young's inequality in the last term containing $\Delta f$. Since
$|\nabla(r^2\nabla f)|\le Cr^2\beta^2$ and
$|\nabla(r^2\beta^2\nabla f)|\le Cr^2\beta^4$, this gives the bound
\[
 C\int_Y r^2\big(\beta^2\|\nabla_y v\|_{H^{1/2}}^2+
 \beta^4\|\Lambda v\|_{H^{1/2}}^2\big)\dx[y]
 \le C\int_Y r^2\beta^3|Nv|^2\dx[y] .
\]
Both errors are at most $C\varepsilon\|Nv\|^2$ by \eqref{profile}.
Together with \eqref{first} this proves \eqref{flat}.

\emph{4. The drift terms.}
For a fixed solution of $P_1u=0$ near the closed ball put
$U(y,z)=u(y+r(y)z)$. By \eqref{tests},
\[
         (\Lambda w,U)=P_{2,y}(\Lambda v,U),
\]
since $P_{2,y}$ acts only on $a$ in $\int a(x,y)u(x)\dx$.
Fix a center $y$ and take $U,U^0$ with the same trace $h$ there,
where $h$ is a finite sum of spherical harmonics with $\|h\|_{H^1}\le1$.
For $U^0$ we can use a harmonic polynomial. For $U$ the identity
extends to the solution on the ball itself by solving on slightly
larger concentric balls with the same angular data. After scaling,
the solutions converge smoothly up to the boundary. All $y$ derivatives
are taken with $u,u^0$ fixed. We use a bounded representative of $b_2$.

Put $Z=U-U^0$. Subtracting \eqref{flattest} at this center gives
\[
 (\Lambda(w-w^0),h)
 =(\Lambda\nabla_y v,b_2h+2\nabla_yZ)
  +(\Lambda v,\Delta_yZ+b_2\cdot\nabla_y U).
\]
Let $\nu$ be the outer unit normal. On the unit ball $Z$
has zero trace and satisfies
$\Delta_z Z=-r b_1(y+rz)\cdot\nabla_z U$. The energy estimate
and the Dirichlet estimate for $\Delta_z$ give
$\|Z\|_{H^2(B_1)}\le Cr$. Thus $\|\nabla_z Z\|_{H^{1/2}}\le Cr$
and $|\nabla_z U|\le C$ on the sphere since $\partial_\nu U^0=\Lambda h$.
There we also have
\[
 (D_z^2Z)\omega=\nabla_{\Sph}\partial_\nu Z+
          \omega\big(\Delta_z Z-(d-1)\partial_\nu Z\big).
\]
As $|\Delta_z Z|\le Cr$ on the sphere by the equation,
$\|(D_z^2Z)\omega\|_{H^{-1/2}}\le Cr$.

The chain rule at $z=\omega$ gives
\begin{align*}
 r\nabla_y Z&=(\omega+\nabla r)\partial_\nu Z,\\
 r\Delta_y Z
   &=r^{-1}\Delta_z Z+\Delta r\,\partial_\nu Z
    +r^{-1}(2\nabla r+|\nabla r|^2\omega)\cdot(D_z^2Z)\omega .
\end{align*}
Since $|\nabla r|=r\beta$ and $|\Delta r|\le Cr\beta^2$, we obtain
\[
 \|\nabla_yZ\|_{H^{1/2}}+r\|\Delta_yZ\|_{H^{-1/2}}
                    +r|\nabla_yU|\le C .
\]
Taking the supremum over $h$ and using
$|w-w^0|\simeq\|\Lambda(w-w^0)\|_{H^{-1}}$ by the zero mean gives
\begin{align*}
 |r(w-w^0)|&\le C\big(r\|\Lambda\nabla_y v\|_{H^{-1/2}}+
                            \|\Lambda v\|_{H^{1/2}}\big)\\
            &\le C\big(r|\Lambda^{1/2}\nabla_y v|+|\Lambda^{3/2}v|\big)\\
            &\le C(r\sqrt\beta+\beta^{-1/2})|Nv|
             \le C\varepsilon |Nv|
\end{align*}
by \eqref{profile}. For small $\varepsilon$, \eqref{flat} thus gives
$\|\Lambda^{1/2}v\|\le\|Nv\|\le C\|rw\|$, as claimed.
\end{proof}

\section{Proofs of Theorem~\ref{main} and Corollary~\ref{piecewise}}\label{sec:reduction}
Figure~\ref{fig:move} illustrates how we extend the conductivities across
$\Sigma$ and how we proceed at an interface.

\begin{center}
\begin{tikzpicture}[scale=.90,line width=.6pt,line join=round,line cap=round,font=\small]
 \fill[GoetheLightBlue] (-3.15,-1.55) rectangle (3.15,0);
 \fill[GoetheLightBlueTwo] (-2.32,0) rectangle (.28,1.08);
 \draw[GoetheBlue,dashed] (-2.32,0)--(-2.32,-.43)
    .. controls (-2.32,-1.21) and (-1.75,-1.30) .. (-.55,-1.30)
    --(1.58,-1.30) .. controls (2.96,-1.30) and (2.96,-.36) .. (1.58,-.36)
    --(.28,-.36)--(.28,0);
 \draw[GoetheBlue] (-2.32,0)--(-2.32,1.08)--(.28,1.08)--(.28,0);
 \draw[GoetheBlue,line width=1.5pt] (-2.32,1.08)--(.28,1.08);
 \draw[GoetheBlue] (-3.15,0)--(3.15,0);
 \draw[GoetheRed,line width=1.5pt] (-2.32,0)--(.28,0);
 \node at (-1.02,.54) {$E$};
 \node[GoetheRed,below] at (-1.82,0) {$\Sigma$};
 \node at (.10,-.83) {$O\cap\Omega$};
 \node at (-2.77,-.88) {$\Omega$};
 \draw[GoetheBlue,line width=.4pt] (1.53,-.36)--(2.07,.52)
    node[above,text=black] {$\partial O$};
 \begin{scope}[xshift=7.15cm,yshift=-.47cm,yscale=-1]
 \fill[GoetheLightBlue] (-3.15,-1.55) rectangle (3.15,1.08);
 \fill[GoetheLightBlueTwo] (-3.15,-1.55)--(-3.15,-.13)--(-2,.23)--(-1,0)--(-.6,.15)
    --(0,0)--(.44,-.09)--(1,0)--(2,.25)--(3.15,.08)--(3.15,-1.55)--cycle;
 \draw[GoetheBlue] (-3.15,-.13)--(-2,.23)--(-1,0)--(-.6,.15)
    --(0,0)--(.44,-.09)--(1,0)--(2,.25)--(3.15,.08);
 \draw[GoetheBlue,dashed] (-1,-.77) rectangle (1,.77);
 \draw[GoetheBlue] (-3.15,-1.55)--(3.15,-1.55);
 \draw[GoetheRed,line width=1.5pt] (-1.85,-1.55)--(1.85,-1.55);
 \node[GoetheRed,below] at (-1.58,-1.55) {$\Sigma$};
 \node at (-2,-.55) {$A$};
 \node at (0,-.42) {$\tau$};
 \node at (-2,.66) {$C$};
 \node at (1.30,.69) {$Q$};
 \end{scope}
\end{tikzpicture}
\captionof{figure}{Extension to $E$ (Theorem~\ref{main}, left) and replacement by $\tau$ in $A$ (Corollary~\ref{piecewise}, right).}\label{fig:move}
\end{center}

\paragraph{A localized potentials argument.}
For locally Lipschitz conductivities we use unique continuation from open
sets. For zero Cauchy data on a Lipschitz boundary patch, extend the solution
by zero and the conductivity by a positive Lipschitz extension in a smaller
chart. The weak equation then holds across the patch.

Write $u_j^g=u_{\sigma_j}^g$. Suppose
$\Lambda_\Sigma(\sigma_1)=\Lambda_\Sigma(\sigma_2)$ and
$U=O\cap\Omega$ is connected, where $O$ is open and meets $\Sigma$.
Let $\sigma_1$ be locally Lipschitz in $U$ and Lipschitz up to
the boundary near some point of $O\cap\Sigma$. If $\sigma_1\ge\sigma_2$
in $U$, then $\sigma_1-\sigma_2$ cannot have a positive lower bound
on any ball $K\Subset U$.

Otherwise, testing the two equations with $u_1^g$ and using equality
of the measured voltages gives the monotonicity identity \cite{HU}
\[
  \int_\Omega(\sigma_1-\sigma_2)|\nabla u_1^g|^2\dx
  =-\int_\Omega\sigma_2|\nabla(u_1^g-u_2^g)|^2\dx\le0.
\]
The lower bound on $K$ and Cauchy--Schwarz give
\[
  \left|\int_K\partial_1 u_1^g\dx\right|
   \le C\|\nabla u_1^g\|_{L^2(\Omega\setminus U)^d}.
\]
Thus the integral defines a bounded linear functional of the exterior
gradient. By Riesz representation on the closure of these gradients it equals
$\int_{\Omega\setminus U} F\cdot\nabla u_1^g\dx$ for some
$F\in L^2(\Omega\setminus U)^d$, cf.\ \cite{G}.
Let $v\in\Hd^1(\Omega)$ solve
\[
 \int_\Omega \sigma_1\nabla v\cdot\nabla w\dx
 =\int_K\partial_1 w\dx-\int_{\Omega\setminus U}F\cdot\nabla w\dx
 \qquad(w\in H^1(\Omega)).
\]
Testing with $u_1^g$ gives $v|_\Sigma=0$.
Hence $v=0$ in $U\setminus\overline K$ by unique continuation
from the patch. Removing an interior ball preserves connectedness
for $d\ge2$. In $K$ the right hand side
vanishes on $H^1_0(K)$, so $v=0$ there as well. A test supported in
$U$ and equal to $x_1$ on $K$ now gives $0=|K|$.

\begin{proof}[Proof of Theorem~\ref{main}]
Assume that the maps agree.
For any two solutions $v_j\in H^1(\Omega)$ with a common load
$\ell\in H^1(\Omega)^*$, $\ell(1)=0$,
testing with $u_j^g$ gives the reciprocity identity
\begin{equation}\label{rec}
 \int_\Omega\sigma_j\nabla v_j\cdot\nabla v\dx=\ell(v)
 \quad(v\in H^1(\Omega))
 \quad\Longrightarrow\quad
 \int_\Sigma g(v_1-v_2)\dx[s]=\ell(u_1^g-u_2^g).
\end{equation}

Near each point of $\Sigma$ the conductivities have Lipschitz representatives
up to the boundary by flattening the graph. Their boundary values
agree, cf.\ \cite{KV1}. Otherwise, interchanging the indices if
necessary, $\sigma_1-\sigma_2$ would have a positive lower bound
in a small boundary chart, contradicting the preceding argument.

\emph{Extending across the boundary.}
Replace $O$ by the union of $O\cap\Omega$ and a small graph box in $O$
at a point of $\Sigma$. This only restricts the measurements.
We again write $\Sigma$ for the patch and normalize voltages there.
On the connected outer part $E=O\setminus\overline\Omega$ of the box
extend both conductivities by the same positive Lipschitz extension of
$\sigma_1$. Since their traces agree, both are now locally Lipschitz in $O$.
Put $X=\Omega\cup O$. For $f\in L^2(X)$ let $S_j f$ solve
\[
 \int_X\sigma_j\nabla S_j f\cdot\nabla v\dx=\int_X fv\dx
\]
where $S_jf,v\in H^1(X)$ have zero trace on the top face of the box.
Here we take the trace in the box, with $\Omega$ below the graph.
Poincar\'e's inequality on the box and
then on $\Omega$ using their overlap gives coercivity. Thus $S_j\colon L^2(X)\to H^1(X)$
are symmetric solution operators.

For $f\in L^2(E)$ take $v_1=(S_1f)|_\Omega$ and define
$\ell$ by \eqref{rec} for $j=1$. It vanishes on functions of zero
trace on $\Sigma$, since they extend by zero to $E$. Solve for $v_2$
with load $\ell$ and the same mean as $v_1$ on $\Sigma$. Since $u_1^g=u_2^g$ on
$\Sigma$, \eqref{rec} gives $v_1=v_2$ there. Replacing $v_1$ by $v_2$
in $S_1f$ thus gives an $H^1(X)$-solution for $\sigma_2$ with load $f$.
Hence $S_1 f=S_2 f$ on $E$. Restricting both operators to $O$ and
applying Corollary~\ref{interior} with $U=E$ and $V=O$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{piecewise}]
Assume that the maps agree. The boundaries of $\Omega$ and of the
subdomains of both partitions form a finite family of closed Lipschitz
surfaces. We call the components of their complement in $\Omega$
\emph{cells}. Each cell lies in one subdomain of each partition, so
both conductivities belong to $W^{1,\infty}$ on it.

\emph{Reaching the cells.}
Add to $\Omega$ a small graph box at $\Sigma$ as above.
Denote the union by $X$ and put $E=X\setminus\overline\Omega$.
Call two cells adjacent if they occupy opposite sides of a graph box
in $X$ in which all surfaces present coincide. Use the same convention
for $E$. Let $R$ be the union of $E$ and all cells reachable from $E$
by a finite chain of distinct adjacent cells. We claim that the union
$U$ of the other cells is empty.

Otherwise the set $Z=X\cap\overline R\cap\overline U$ is nonempty,
since $R\cup U$ is dense in the connected set $X$.
Choose $z\in Z$ lying on the fewest surfaces and take one of them,
$S$. A graph box about $z$ meets only surfaces through $z$.
By minimality $Z$ lies on all these surfaces in this box.
On either connected side of $S$, the disjoint relatively closed sets
$\overline R$ and $\overline U$ cover that side, so one is empty there.
Since $z\in Z$, the two sides meet $R$ and $U$, respectively.
By density their common boundary
lies in $Z$. Thus $S$ lies locally in every other surface through
$z$, so these surfaces coincide locally. Indeed, in a smaller graph
box of any such surface its two sides avoid $S$ and must lie on
opposite sides of $S$. Their common boundary thus lies in $S$.
We obtain a box in which just one graph separates a reached cell
or $E$ from an unreached cell, a contradiction.

\emph{Replacing the conductivity.}
Let $A\subseteq\Omega$ be open and connected, with
$\sigma_1=\sigma_2$ locally Lipschitz in $A$. Assume $A$ contains the
inner side of a chart at some point of $\Sigma$ where both
conductivities are Lipschitz up to the boundary. Replacing both
conductivities in $A$ by any $\tau\in L^\infty_+(\Omega)$ gives
$\widetilde\sigma_j$ with
$\Lambda_\Sigma(\widetilde\sigma_1)=\Lambda_\Sigma(\widetilde\sigma_2)$.

Indeed, $u_1^h=u_2^h$ in $A$ for every $h$ by unique continuation
from $\Sigma$. For $v_1=u_{\widetilde\sigma_1}^g$ put
\[
 \ell(v)=\int_\Sigma gv\dx[s]
        +\int_A(\sigma_1-\tau)\nabla v_1\cdot\nabla v\dx .
\]
This is the load of $v_1$ for $\sigma_1$. Solve for $v_2$ with
$\sigma_2$, load $\ell$ and zero mean on $\Sigma$.
Since $\ell(u_1^h-u_2^h)=0$ for every $h$, \eqref{rec} gives
$v_1=v_2$ on $\Sigma$. The loads cancel in the difference equation,
so $v_1=v_2$ also in $A$ by unique continuation. Substitution gives
$v_2=u_{\widetilde\sigma_2}^g$, proving the claim.

\emph{Crossing an interface.}
The first cell of a chain meets $\Sigma$ along a graph patch.
Restrict the measurements to this patch. In each application of
Theorem~\ref{main} or the localized potentials argument below, adjoin
the corresponding boundary chart to the open region under consideration.
Its inner part lies in the first cell. Theorem~\ref{main} thus gives
equality throughout this cell.
Let $A$ be the region reached so far, initially this first cell,
and $C$ the next cell. Take a graph box $Q\Subset\Omega$ at their
common interface. Choose a Lipschitz extension $\tau\in L^\infty_+(\Omega)$ of
$\sigma_1|_{C\cap Q}$ to $\Omega$ and replace both conductivities
in $A$ by $\tau$. The first is now locally Lipschitz in $A\cup Q$.

The traces from $C$ agree on the interface. Otherwise, after
shrinking $Q$ and, if necessary, interchanging the indices before the
replacement,
$\sigma_1-\sigma_2$ has a positive lower bound in $C\cap Q$.
The localized potentials argument on $U=A\cup Q$ rules this out,
since the replacements agree in $A$.

The matching traces give $\widetilde\sigma_j\in W^{1,\infty}(A\cup Q\cup C)$.
Indeed, each replacement equals $\tau$ on $A$ and $\sigma_j$ on $C$.
Theorem~\ref{main} applied to $A\cup Q\cup C$ with the initial chart
now gives equality in $C$, where neither coefficient was changed.
Continue with the replacements and $A\cup Q\cup C$ in place of $A$.
Each new cell still carries the original conductivities. This proves
equality almost everywhere. The converse is immediate.
\end{proof}

\paragraph{Piecewise $C^{0,1/2}$ conductivities in dimension three.}
For $d=3$, Demin's interior continuation argument
\cite[Sections~3.3 and 13--15]{D} allows us to replace Lipschitz
continuity of the conductivities by $C^{0,1/2}$ continuity up to the
boundary of each piece in Corollary~\ref{piecewise}.
Unique continuation holds by Liu \cite[Theorem~1.2]{LiuUCP}.
At an interface we use a
$C^{0,1/2}$ extension. Matching traces then give local $C^{0,1/2}$
continuity across the interface.

Only the application of Corollary~\ref{interior} needs to be replaced.
Let $B\Subset O$ be a ball. Restrict $S_j$ to $B$ and subtract the
Dirichlet solution operator on $B$. The difference is symmetric
and has $\sigma_j$-harmonic range. By the interior estimate it maps
$L^2(B)$ boundedly into $L^\infty$ on any smaller concentric ball.
By duality it thus maps $L^1$ on the smaller ball into $L^2(B)$.
Applying the interior estimate once more gives a bounded kernel on
the product of the smaller ball with itself. By symmetry and the
range property this kernel is $\sigma_j$-harmonic in each variable.
Thus the kernels of $S_j$ have the same unit pole and the same local
bound $C|x-y|^{-1}$ as the Dirichlet Green functions.

The conductivities and the interior measurements already agree in $E$.
Let $A$ be the component of $\operatorname{int}_O\{\sigma_1=\sigma_2\}$
containing $E$. As in the proof of Corollary~\ref{interior}, unique
continuation and symmetry give equality of the measurements in $A$.
If $A\ne O$, there is a ball in $A$ whose closure meets $O\setminus A$
at a point $p$. Demin's argument uses only the two kernels near $p$
and gives $\sigma_1=\sigma_2$ in a neighborhood of $p$,
contradicting $p\notin A$.

\begin{samepage}
\paragraph{Use of generative AI.}
OpenAI Codex and Anthropic Claude were used in developing the
mathematical arguments, writing the manuscript and checking the proofs.
The author acknowledges OpenAI and Anthropic for providing access to
\emph{ChatGPT for Academic Researchers} and the \emph{Claude Team plan
for scientists}, respectively.\par
\end{samepage}

\begingroup
\small\raggedright
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\endgroup
\end{document}